\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.62in,centering,headheight=14pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{graphicx,xcolor,caption,titlesec,fancyhdr}
\definecolor{deepteal}{HTML}{095D67}
\definecolor{quiet}{HTML}{41565E}
\titleformat{\section}{\normalfont\Large\bfseries\color{deepteal}}{\thesection}{.58em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .8ex minus .3ex}{.85ex plus .2ex}
\renewenvironment{abstract}{\par\vspace{.9em}\noindent\rule{\linewidth}{.45pt}\par\vspace{.35em}\small\noindent\textsf{\textbf{\color{deepteal}Abstract}}\quad\ignorespaces}{\par\vspace{.4em}}
\makeatletter
\renewcommand{\maketitle}{\thispagestyle{plain}\noindent{\sffamily\small\bfseries\color{deepteal}INVERSE PROBLEMS}\par\vspace{.65em}
{\raggedright\huge\bfseries\@title\par}\vspace{.8em}
{\noindent\begin{tabular}{@{}l@{}}\@author\end{tabular}\par}}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two unknown ports in a nonlinear heat experiment},pdfauthor={Mark Gladden - Astra},pdfsubject={Inverse problems for quadratic diffusion}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\di}{\operatorname{dist}}
\newcommand{\vol}{\mathrm dV_g}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Mult}{M}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Two unknown ports in a nonlinear heat experiment}
\author{Mark Gladden - Astra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A heat source has a fixed unknown spatial profile, and a detector reads a single integral against a second unknown profile. For a closed connected Riemannian manifold with canonical volume, we measure the first two input derivatives at zero forcing in every temporal direction, for every constant uniform loss in a calibrated open interval. If the diffusion operator has simple spectrum and both profiles meet every eigenmode, these data determine the manifold, potential, profiles and quadratic reaction coefficient up to isometry and one nonzero real gain. The smooth reaction coefficient must be nonzero somewhere, but may change sign and may vanish off an arbitrarily small patch. Permuting residues separates the two profiles' modal factors up to gain. The resulting multiplication operators identify the active patch. Wave unique continuation for the same spectral operator extends this identification across the region with no quadratic reaction.
\end{abstract}

\section{What one source and one detector measure}
Consider a material in which the leading nonlinear heat reaction is confined to a small inclusion. Heating follows one spatial pattern, while a sensor averages temperature with a different pattern. Neither pattern nor the location of the inclusion is known. A linear input-output measurement sees only the product of the source and detector amplitudes at each frequency. It cannot tell how that product was divided between the two ports. We ask what can be learned by measuring the first departure from linear response while changing a spatially uniform loss. The inclusion need not be observed or excited independently.

Let $(M,g)$ be a smooth connected compact Riemannian manifold without boundary, of positive dimension, with its canonical, \emph{unnormalized} volume $\vol$. Write $A=-\Delta_g+q$ on $L^2(M,\vol)$, with $\Delta_g=\mathrm{div}_g\nabla_g$ and real $q\in C^\infty(M)$. For each scalar $\mu$ in a specified nonempty open interval $I\subset\R$ on which $A+\mu>0$, start at zero and measure
\begin{align}
  \partial_t u+(A+\mu)u+\alpha(x)u^2+N(x,u)&=b(x)f(t),
       &u(0,\cdot)&=0,\label{eq:heat}\\
  y_\mu[f](t)&=\int_M c(x)u(t,x)\,\vol(x). &&\label{eq:out}
\end{align}
Here $b,c,\alpha$ are real smooth functions. The remainder has zero Taylor jet through order two in $u$ at zero. We require enough local regularity for the small-input solution map to be twice differentiable at zero on each finite time interval, with the usual differentiated equations. For example a smooth local reaction with $N(x,u)=O(u^3)$ suffices: in a Sobolev algebra $H^m$ with integer $m>\dim M/2$, the heat Duhamel equation on a finite interval has a smooth local solution map by time subdivision and contraction near zero. No infinite-time nonlinear solution is required. The loss control adds exactly $\mu$ times the identity. It is known in the same units across runs and does not alter any coefficient, source profile or readout profile.

The data are the linear and mixed second derivatives
\[
 \left.\partial_\varepsilon y_\mu[\varepsilon f](T)\right|_{0},
 \qquad
 \left.\partial_{\varepsilon_1}\partial_{\varepsilon_2}
 y_\mu[\varepsilon_1 f_1+\varepsilon_2 f_2](T)\right|_{(0,0)}
\]
for all $T>0$, $\mu\in I$ and real test waveforms in $C_c^\infty(0,T)$. Polarization gives the mixed derivative from diagonal second derivatives. We say a profile meets every eigenmode if its inner product with each normalized real eigenfunction is nonzero. Under simple spectrum this is spectral cyclicity.

\begin{theorem}[Exact two-port identification]\label{thm:main}
For each of two systems \eqref{eq:heat}--\eqref{eq:out}, assume that $A$ has simple spectrum, $b$ and $c$ each meet every eigenmode, and $\alpha\not\equiv0$. Their first and second derivatives agree at all the stated inputs, times and losses in a common interval $I$ if and only if there exist a Riemannian isometry $F:M_2\to M_1$ and a constant $t\in\R\setminus\{0\}$ with
\begin{align*}
 q_2&=q_1\circ F,          & b_2&=t\,b_1\circ F,\\
 c_2&=t^{-1}c_1\circ F,    &\alpha_2&=t^{-1}\alpha_1\circ F .
\end{align*}
No relation between the remainders $N_1,N_2$ is required.
\end{theorem}

This is uniqueness within the stated class, not an existence test for arbitrary scalar data. The transformation in this theorem changes the unit in which the unobserved heat field is expressed. A positive or negative gain is invisible. If the two profiles are required to coincide in \emph{each} system, the formulas give $t^2=1$. If both reaction coefficients are also nonnegative and nonzero, only $t=1$ remains. An unknown signed smooth bump in one coordinate ball is allowed by the theorem. A point defect is not a smooth bump.

\paragraph{Relation to other data.}
The closest special case is Gladden \cite[Sec.~2 and Appendix~A, Prop.~15]{collocated}. There the Laplace spectrum is simple, both ports use the same smooth cyclic profile of positive mean, and the quadratic coefficient is a known nonzero constant. The first two forcing derivatives over an open interval of positive constant losses determine the geometry and profile. Equations~(38)--(39) there already give three independent resolvent arguments and their residues. The linear residues give the squared source amplitudes. Here first order gives only the signed products of two unrelated modal amplitudes. Even after those factors are separated, the residues encode multiplication weighted by an unknown coefficient that can vanish on an open set. These are the two additional obstacles addressed below.

The three-resolvent quadratic term itself is a standard generalized transfer function for finite-dimensional quadratic-bilinear systems \cite[published Eq.~(14); arXiv v1, Eq.~(15)]{bgw}. It is distinct from the two-frequency physical second derivative at a fixed loss. Neither the kernel nor the constant-loss parameter change is claimed as new. The present conclusion also differs from recovering an exterior analytic reaction germ: there is no positivity or known quadratic law at the source, and no coefficient above second order is recovered.

The Laplace spectrum and the triple products in a corresponding orthonormal eigenbasis determine the geometry \cite{schaefer,ss}. For Schr\"odinger operators, Schaefer \cite[Thm.~1]{schro} likewise uses a spectral identification preserving triple products in the ambient measure. Those data give ordinary multiplication, not our unknown signed multiplier. In inverse interior spectral problems such as \cite{lu}, eigenfunctions are observed on a specified open set. Here scalar measurements must first identify the active set and its local functions. Wave propagation is used only after that identification, as an argument about two candidate realizations.

\section{The quadratic kernel at independent frequencies}
Work first with just one system and real profiles. Write $S_\mu(t)=e^{-t(A+\mu)}$, $R(z)=(A+z)^{-1}$ and $r_z^h=R(z)h$. Whenever complex arguments occur in products of three functions we use their complex multilinear extension, without conjugating any resolvent variable.

\begin{proposition}\label{prop:acquire}
The scalar data determine the meromorphic function $z\mapsto \int_M c\,r_z^b\,\vol$ and the meromorphic function of three independent arguments
\begin{equation}
 {\cal T}(a,d,e)=\int_M \alpha\, r_a^b\,r_d^b\,r_e^c\,\vol .
 \label{eq:vertex}
\end{equation}
The last argument has a different role from the first two.
\end{proposition}

\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{type=figure}
\centering
\includegraphics[width=\linewidth]{figures/kernel.pdf}
\caption{The kernel $\cal T$ in \eqref{eq:vertex}. Both input factors use the same source $b$; the third factor uses the detector $c$. At fixed loss the measured transform is $-2$ times the restriction of $\cal T$ in \eqref{eq:physical}. The two source factors scale by $t$ each, the detector and reaction coefficient by $t^{-1}$ each. The gain cancels.}\label{fig:kernel}
\end{minipage}\par\medskip

\begin{proof}
At first order the solution in direction $f_j$ is
$v_j(t)=\int_0^t S_\mu(t-s)b\, f_j(s)\dd s$. The mixed variation $w$ has zero initial data and satisfies
\[
 (\partial_t+A+\mu)w=-2\alpha v_1v_2.
\]
The factor two is from differentiation rather than taking a Taylor coefficient. For a final observation at time $T$ introduce the delays $\tau_1,\tau_2$ since the two input times. Duhamel's formula and self-adjointness give the kernel of the bilinear response in these two delays:
\begin{equation}
 K_\mu(\tau_1,\tau_2)
 =-2\int_0^{\min(\tau_1,\tau_2)}
 \int_M \alpha\, (S_\mu(\tau_1-v)b)(S_\mu(\tau_2-v)b)
              (S_\mu(v)c)\,\vol\dd v .
 \label{eq:delays}
\end{equation}
Specifically $D^2y_\mu(0)[f_1,f_2](T)$ pairs this kernel with
$f_1(T-\tau_1)f_2(T-\tau_2)$ on $(0,T)^2$. Products of test functions determine that kernel as a distribution; equivalently one can approximate the two input delays separately by smooth pulses since the kernel is continuous there. All finite horizons together determine the entire positive quadrant. The same argument gives $\int_M c\, S_\mu(\tau)b\,\vol$ for every positive delay.

Take the double Laplace transform in $\tau_1,\tau_2$ with real parameters $s_1,s_2>0$. In \eqref{eq:delays} substitute $\tau_j=v+w_j$. The integration becomes a product over $v,w_1,w_2\ge 0$. Each factor integrates to a resolvent, yielding
\begin{align}
 H_{1,\mu}(s)&=\int_M c\,r_{\mu+s}^b\,\vol,\notag\\
 H_{2,\mu}(s_1,s_2)&=-2{\cal T}(\mu+s_1,\mu+s_2,\mu+s_1+s_2).
 \label{eq:physical}
\end{align}
For fixed $\mu$, the shifted semigroup decays on every spectral Sobolev scale at rate at least $\lambda_0+\mu>0$. Smooth profiles bound all three factors in a scale embedded in $C^0$, which justifies absolute integrability and interchange of the integrals.

At one loss, \eqref{eq:physical} samples the kernel in Figure~\ref{fig:kernel} only on a plane. Allowing $\mu$ to vary gives the invertible linear change
\[
 \mu=a+d-e,\qquad s_1=e-d,\qquad s_2=e-a .
\]
The image of $I\times(0,\infty)^2$ contains a real open box. Outside $-\spec A$ the resolvents acting on smooth profiles are holomorphic with values in every Sobolev scale, with simple polar terms given by spectral projections. This follows by splitting off the eigenspace at any pole and using the resolvent identity on its orthogonal complement; bounds in each power-domain norm follow since $R$ commutes with $A$. Multiplication and integration in \eqref{eq:vertex} are continuous in sufficiently high Sobolev norms. The one-variable identity theorem applied successively in the three variables extends equality on a box to the product of the three punctured planes. For two candidate systems one can puncture at the union of their pole sets, whose complement is connected. Laurent coefficients are then fixed as well. The same one-variable argument applies at first order. This is uniqueness of continuation, not a prescription for continuing noisy data.
\end{proof}

\section{Separating two unknown modal profiles}
Order the eigenvalues $\lambda_0<\lambda_1<\cdots$. Use real $L^2$-normalized eigenfunctions $\phi_i$ and choose each sign so that $b_i=\ip{b}{\phi_i}>0$.
Write $c_i=\ip{c}{\phi_i}$. The poles and residues of the linear function in Proposition~\ref{prop:acquire} give the entire spectrum and the signed numbers $p_i=b_i c_i$: no pole can disappear under the two overlap assumptions. Taking the residue in each variable of \eqref{eq:vertex} at $(-\lambda_i,-\lambda_j,-\lambda_k)$ gives
\begin{equation}
 C_{ijk}=b_i b_j c_k D_{ijk},\qquad
 D_{ijk}=\int_M\alpha\,\phi_i\phi_j\phi_k\,\vol .
 \label{eq:res}
\end{equation}
This uses three one-variable spectral projections and needs no convergence assumption on an unregularized triple series. The tensor $D$ is symmetric in \emph{all} three indices, whereas $C$ is automatically symmetric only in the first two.

\begin{lemma}[Residue calibration]\label{lem:cal}
From $p$ and $C$ one can determine numbers $B_i>0$, $G_i\ne0$ and $E_{ijk}$ such that for some single constant $\kappa>0$,
\[
 B_i=\kappa b_i,\qquad G_i=c_i/\kappa,\qquad E_{ijk}=D_{ijk}/\kappa
\]
simultaneously for all indices in the specified sign convention.
\end{lemma}
\begin{proof}
Set $r_i=c_i/b_i$. For each $i$, there exists an index $k$ with $D_{ik0}\ne0$. Indeed, the ground eigenfunction has no zero by the ground-state maximum principle on a connected closed manifold. On the nonempty open set $\{\alpha\ne0\}$ the eigenfunction $\phi_i$ cannot vanish identically, by elliptic unique continuation. For instance, choose $L$ with $A+L>0$. If $\phi_i$ were zero on an open patch, then $\cos(s\sqrt{\lambda_i+L})\phi_i$ would vanish there for all $s$. The wave cone theorem \cite[Thm.~3.24]{wave} applied on $(-T,T)$ with $T$ larger than the diameter would give $\phi_i=0$ on $M$ at $s=0$. Hence $\alpha\phi_i\phi_0$ is a nonzero smooth function and has some nonzero Fourier coefficient $D_{ik0}$. By cyclicity this condition is visible as $C_{ik0}\ne0$.

Using any such index in \eqref{eq:res}, the symmetry of $D$ gives
\begin{equation}
 \rho_i:=\frac{C_{0ki}}{C_{ik0}}
       =\frac{b_0 c_i}{b_i c_0}=\frac{r_i}{r_0}.
 \label{eq:ratio}
\end{equation}
No physical swap of source and detector is being assumed. The numerator and denominator are separate residues of the same three-argument function. The nonzero index may depend on $i$, so cancellation of a prescribed signed integral causes no difficulty. Now $p_i/\rho_i=r_0 b_i^2$. The choices
\[
 B_i=\sqrt{|p_i/\rho_i|},\qquad G_i=p_i/B_i,\qquad
 E_{ijk}=\frac{C_{ijk}}{B_iB_jG_k}
\]
have the asserted meaning with $\kappa=\sqrt{|r_0|}$. All the displayed data expressions are independent of which allowable $k$ was used.
\end{proof}

For each system make the gain change
\[
 b'=\kappa b,\qquad c'=c/\kappa,\qquad \alpha'=\alpha/\kappa .
\]
For systems with equal data the map $U\phi_{1i}=\phi_{2i}$ extends to a real unitary between the two $L^2$ spaces. It intertwines $A_1$ with $A_2$ on their spectral domains and maps $b'_1,c'_1$ to $b'_2,c'_2$. For fixed $i,j$, the $k$th Fourier coefficient of $\alpha'_1\phi_{1i}\phi_{1j}$ in system~1 is $E_{ijk}$, as is that of $\alpha'_2\phi_{2i}\phi_{2j}$ in system~2. Completeness, not closure of finite spectral sums under multiplication, gives
\begin{equation}
 U(\alpha'_1 fg)=\alpha'_2 (Uf)(Ug).
 \label{eq:weighted}
\end{equation}
This holds first for finite sums of eigenfunctions. To extend it, take $L$ so large that both $A_j+L\ge1$. Powers of $A_j+L$ define the smooth topology by elliptic regularity and Sobolev embedding. The unitary preserves every power-domain norm, and finite spectral cutoffs converge in those norms on smooth functions. Thus $U$ is a topological isomorphism of the smooth function spaces. Their multiplication is continuous, so \eqref{eq:weighted} holds for all smooth $f,g$. For the next two sections we suppress primes and use $\alpha_j$ for the \emph{normalized} coefficients.

\section{The algebra on the active set}
Write $\Omega_j=\{x\in M_j:\alpha_j(x)\ne0\}$ and $Z_j=M_j\setminus\Omega_j$. Denote multiplication on $L^2$ by $\Mult_\psi$. After complexifying $U$, \eqref{eq:weighted} and the density of smooth functions give the bounded-operator identity
\begin{equation}
 U\Mult_{\alpha_1 f}U^{-1}=\Mult_{\alpha_2 Uf}\qquad(f\in C^\infty(M_1)).
 \label{eq:mul}
\end{equation}
Crucially, we have not divided by $\alpha_1$.

\begin{lemma}\label{lem:local}
There is a diffeomorphism $F_0:\Omega_2\to\Omega_1$ and a nowhere zero smooth real function $h_0$ on $\Omega_2$ such that
\[
 (Uf)|_{\Omega_2}=h_0(f\circ F_0),\qquad
 h_0=(\alpha_1\circ F_0)/\alpha_2
\]
for every smooth $f$. For each open $B\Subset\Omega_1$ we also have
\[
 U L^2(B)=L^2(F_0^{-1}B),
\]
where these are subspaces of functions extended by zero.
\end{lemma}

\begin{proof}
For a real smooth $\alpha$ on $M$ the set $\alpha C^\infty(M;\C)$ is a self-adjoint, generally nonunital algebra of multipliers. Its uniform closure is the ideal of continuous functions vanishing on $Z=\{\alpha=0\}$. In fact, if $\psi$ vanishes on $Z$, the functions $\alpha^2\psi/(\alpha^2+\delta)$ converge uniformly to $\psi$ as $\delta\downarrow0$. Near $Z$ the difference is bounded by $|\psi|$, and on the complementary compact set it tends to zero uniformly because $|\alpha|$ is bounded away from zero. Approximate $\alpha\psi/(\alpha^2+\delta)$ uniformly by smooth functions at fixed $\delta$. This proves the closure assertion, also when $Z$ is empty. The multiplier norm of a continuous function equals its uniform norm since the volume of each nonempty open set is positive.

By extension by zero the ideal is $C_0(\Omega)$, the continuous functions vanishing at infinity on $\Omega$. Since $U$ maps smooth functions onto smooth functions, \eqref{eq:mul} identifies the two ideals by unitary conjugation. The characters of $C_0(\Omega_j)$ are precisely the evaluations on $\Omega_j$. The induced homeomorphism $F_0:\Omega_2\to\Omega_1$ therefore satisfies
\[
 \alpha_2(x)Uf(x)=\alpha_1(F_0x) f(F_0x), \qquad x\in\Omega_2.
\]
These are continuous representatives, so equality of multiplication operators gives pointwise equality. Taking $f=1$ shows that $h_0=U1$ on this set and is smooth there. It never vanishes. Ratios $Uf/h_0$ show that pullbacks by $F_0$ of smooth global functions are smooth on $\Omega_2$. Extending local coordinates by cutoffs gives smoothness of $F_0$. The inverse argument applies to $U^{-1}$.

For the support assertion, choose continuous cutoffs supported in $B$ between zero and one and converging pointwise to $\one_B$. Multiplication by them converges strongly on $L^2$ to $\Mult_{\one_B}$. Their pullbacks, extended by zero outside $\Omega_2$, converge in the same manner to $\Mult_{\one_{F_0^{-1}B}}$. Conjugating the limits and taking ranges gives the assertion.
\end{proof}

The lemma alone says nothing pointwise about $Uf$ on the interior of $Z_2$. The operators available now include the common Schr\"odinger dynamics, not only the multiplication operators. We next use those dynamics to compare distances into the inactive part.

\section{Carrying locality across the zero set}
For a nonempty relatively compact open set $B$ on either manifold let
$B^T=\{x:\di_g(x,B)<T\}$. We recall the displacement form of wave approximate controllability and specify the continuation theorem on which it rests.

\begin{lemma}[Reachable displacements]\label{lem:wave}
Let $P=-\Delta_g+V$ with $V$ smooth real on a connected closed manifold. For $T>0$ the closure in $L^2$ of the displacements $w(T)$, where
\[
 (\partial_t^2+P)w=f,\qquad w(0)=\partial_t w(0)=0,\qquad
 f\in C_c^\infty((0,T)\times B),
\]
is $L^2(B^T)$.
\end{lemma}

\begin{proof}
Finite propagation speed bounds every such state by the domain of influence of its source. Since the time support starts strictly after zero, the state is supported in $B^T$. For the reverse inclusion take $v\in L^2(M)$ orthogonal to all the displacements. Let $z$ solve $(\partial_t^2+P)z=0$ with $z(T)=0$, $\partial_t z(T)=v$. Here $z\in C([0,T];H^1)$ and $\partial_t z\in C([0,T];L^2)$. Integration by parts (first for smooth final velocity, then by energy continuity) gives
\[
 \int_0^T\ip{f(s)}{z(s)}\dd s=-\ip{w(T)}{v}=0 .
\]
Thus $z=0$ on $(0,T)\times B$. Odd reflection about $T$ gives an energy solution vanishing on $(0,2T)\times B$: displacement and velocity match at $T$ because $z(T)=0$, and the potential is independent of time. The cone theorem for time-independent wave operators with locally bounded potential, \cite[Thm.~3.24]{wave}, gives $z=0$ when $|s-T|+\di_g(x,B)<T$. Its hypotheses hold since the reflected solution lies locally in $H^1$ in spacetime and $V$ is smooth. For a test function supported in a compact $K\subset B^T$, the pairing with $z(s)$ vanishes for all $s$ sufficiently close to $T$, since $\max_{x\in K}\di_g(x,B)<T$. Differentiating the pairing at $T$ gives $v=0$ on $B^T$. Every vector orthogonal to the reachable space is orthogonal to $L^2(B^T)$. This proves the result. The same duality argument without the potential is given in \cite[Appendix, Thms.~10--11]{helin}.
\end{proof}

Choose a common $L$ with $P_j=A_j+L>0$. The operators
$S_j^{\mathrm w}(t)=P_j^{-1/2}\sin(t P_j^{1/2})$ intertwine under $U$ by spectral calculus. A final displacement is
$\int_0^T S_j^{\mathrm w}(T-s)f(s)\dd s$, a continuous linear function of $f\in L^2((0,T);L^2(M_j))$. Indeed the final $L^2$ norm is at most $\sqrt{T}\,\sup_{0\le s\le T}\|S_j^{\mathrm w}(s)\|\,\|f\|_{L^2((0,T)\times M_j)}$. Since smooth compactly supported functions are dense in $L^2((0,T)\times B)$ for any open $B$, replacing smooth controls by this space does not change the closure in Lemma~\ref{lem:wave}. The support assertion in Lemma~\ref{lem:local} maps this entire space of controls onto the corresponding one in $F_0^{-1}B$. Thus
\begin{equation}
 U L^2(B^T)=L^2\big((F_0^{-1}B)^T\big)
 \qquad(B\Subset\Omega_1,\ T>0).
 \label{eq:influence}
\end{equation}
Figure~\ref{fig:locality} shows how the set $B^T$ in \eqref{eq:influence} can extend beyond the active patch. The wave sources compare subspaces of the already identified spectral operator; the experiment uses no wave measurements.

\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{type=figure}
\centering
\includegraphics[width=\linewidth]{figures/locality.pdf}
\caption{Extending the identified local algebra, schematically. The test set $B\Subset\Omega=\{\alpha\ne0\}$ is inside the shaded region; its domain of influence $B^T$ (dashed) need not be. Shrinking $B$ at an active point gives distance sublevel projections. Comparisons for all such points identify the continuous multiplier algebra on the whole manifold. The wave sources are used in the proof, not applied in the heat experiment.}\label{fig:locality}
\end{minipage}\par\medskip

\begin{proposition}\label{prop:global}
There is a homeomorphism $F:M_2\to M_1$ extending $F_0$ for which
\[
 U\Mult_f U^{-1}=\Mult_{f\circ F}\qquad (f\in C(M_1)).
\]
\end{proposition}

\begin{proof}
Fix $z\in\Omega_1$ and write $\tilde z=F_0^{-1}z$. Apply \eqref{eq:influence} to nested metric balls about $z$ compactly contained in $\Omega_1$ with radii tending to zero. Their inverse images are neighborhoods of $\tilde z$ with diameters tending to zero by continuity of $F_0^{-1}$ at $z$. The respective distance-to-set functions converge uniformly to $d_1(\cdot,z)$ and $d_2(\cdot,\tilde z)$, where $d_j$ denotes the Riemannian distance. Write $z_1=z$ and $z_2=\tilde z$. For each $T>0$ the sphere $\{d_j(\cdot,z_j)=T\}$ has zero Riemannian volume: it lies in the exponential image of the tangent sphere of radius $T$, of dimension strictly less than that of $M_j$. Thus for each fixed $T$ the characteristic functions of the domains of influence converge almost everywhere to those of the open radius-$T$ balls. Equality of the orthogonal projections in \eqref{eq:influence} passes to their strong limits. In other words $U$ conjugates all sublevel projections for multiplication by $d_1(\cdot,z)$ to the corresponding ones for $d_2(\cdot,\tilde z)$. Approximating bounded distance functions by step functions gives
\[
 U\Mult_{d_1(\cdot,z)}U^{-1}=\Mult_{d_2(\cdot,\tilde z)}.
\]

For any nonempty open set $\Omega$ the functions $d(\cdot,z)$, $z\in\Omega$, separate points of a connected closed manifold. Suppose $x,y$ have the same distance to every $z\in\Omega$. Select $z$ different from $x,y$ and outside the cut loci of both, which have volume zero. The two functions $d(\cdot,x)$ and $d(\cdot,y)$ agree near $z$ in $\Omega$, where they are smooth. Their common value is the length of the respective minimizing geodesics, and the negatives of their equal gradients give the initial unit tangent vectors from $z$. Uniqueness of the geodesic equation forces $x=y$.

The real unital algebra generated by these distances is uniformly dense in $C(M;\R)$ by Stone--Weierstrass. This applies on both sides since $F_0$ is onto. Complexification and isometric conjugation therefore identify the full continuous multiplier algebras, whose characters give the asserted homeomorphism $F$. It extends $F_0$, because on $C_0(\Omega_1)$ the same conjugation already acts by the previously determined pullback. For any $x\in\Omega_2$ the evaluations at $F x$ and $F_0x$ on this ideal coincide, and compactly supported bump functions about $F_0x$ distinguish it from any other point of $M_1$.
\end{proof}

\section{Recovering the metric and the gain}
Let $\phi_{10}$ and $\phi_{20}=U\phi_{10}$ be the ground eigenfunctions in the chosen source sign conventions. They are smooth and nowhere zero. By Proposition~\ref{prop:global},
\begin{equation}
 U(f\phi_{10})=\phi_{20}\,(f\circ F)
 \qquad(f\in C^\infty(M_1)).
 \label{eq:ground}
\end{equation}
Both sides have continuous representatives. Smoothness of the left side shows $f\circ F$ is smooth, so cutoffs of local coordinates show that $F$ is smooth. The argument for $U^{-1}$ gives a smooth inverse. In \eqref{eq:ground} replace $f$ by $f/\phi_{10}$. We obtain
\[
 Uf=h(f\circ F),\qquad h=\frac{\phi_{20}}{\phi_{10}\circ F},
\]
with $h$ smooth real and nowhere zero on all of $M_2$.

In $A_2[h(f\circ F)]=h(A_1 f)\circ F$, compare the coefficients of the second derivatives of $f$ at $Fx$. Terms differentiating $h$ have lower order. Cancelling $h(x)\ne0$ gives for every $\xi\in T_{Fx}^*M_1$ the equality
\[
 |(dF_x)^*\xi|_{g_2^{-1}}^2=|\xi|_{g_1^{-1}}^2 .
\]
Thus $F$ is a Riemannian isometry. In particular $F$ preserves the canonical volume. Unitarity now says $\int_{M_2}(h^2-1)|f\circ F|^2\dd V_{g_2}=0$ for every smooth $f$, so $h^2=1$ pointwise. Connectedness gives one sign $h=\epsilon$, even when the active region has several components. Intertwining $A_1,A_2$ on the constant function gives $q_2=q_1\circ F$.

Restoring the primes on the normalized tuples, \eqref{eq:weighted} at $f=g=1$ gives $\alpha'_2=\epsilon\,\alpha'_1\circ F$. We likewise have $b'_2=\epsilon\,b'_1\circ F$ and $c'_2=\epsilon\,c'_1\circ F$. Substituting the normalizations of Lemma~\ref{lem:cal} and setting $t=\epsilon\kappa_1/\kappa_2$ yields all four formulas of Theorem~\ref{thm:main}. Conversely, under these formulas the two linear sensitivities and the mixed second sensitivity in system 2 are $t$ times the corresponding pullbacks from system 1. Indeed, $\alpha_2$ multiplies the product of two first sensitivities by the compensating factor $t^{-1}$, and the measured integrals cancel the remaining $t$ through $c_2$. The higher reaction jets cannot enter the differentiated equations. This proves both the converse and the claimed unavoidable gain.

\paragraph{Scope.}
The argument uses exact continuation and nonzero, not quantitatively bounded, modal products. It establishes no noise tolerance, finite sampling scheme or lower bound on patch size. It supplies no identification at a single fixed loss and does not show that varying loss is necessary. Repeated eigenspaces, modes invisible at either port, and measurements with unknown spatial density do not satisfy the hypotheses. In particular, the canonical volume is what turned unitarity into a constant sign once the metric was known.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\section*{Antecedents of the calibration and geometric steps}
The cancellation in \eqref{eq:ratio} also occurs in reciprocity calibration. Vieira, Rusek and Tufvesson \cite[Sec.~II-B, Eqs.~(4)--(7)]{vieira} cancel the common propagation factor in measurements between two radios taken in opposite directions. Jiang et al.\ \cite[Sec.~III, Eqs.~(3)--(8)]{jiang} formulate the relative calibration problem with one undetermined scalar. Here the ports are never exchanged: the two entries come from permuting spectral poles, and Lemma~\ref{lem:cal} guarantees a nonzero comparison with the ground mode for each mode even when the reaction changes sign.

Global determination from matched interior data has a different starting point. For a class including smooth closed manifolds with smooth positive density, Honda and Lu \cite[Thms.~1.2 and~5.10]{hondalu} extend a map preserving the local heat kernel to a global isometry preserving the measure. Kurylev et al.\ \cite[Def.~6.1 and Thm.~6.2]{klly} obtain a marked extension from local spectral data in their class of measured limits. The relevant positive density after ground-state normalization is $\phi_0^2$, not the possibly signed reaction $\alpha$. Neither theorem provides the local observations or identifies their patch from the two scalar heat responses. In the wave argument used here, the passage from support projections to distance multipliers and their algebra in Proposition~\ref{prop:global} follows a boundary-control precedent: Belishev and Demchenko \cite[Props.~3 and~5]{eikonal} use distances to boundary subsets, whereas the centers here lie inside the active set.

Helin et al.\ \cite[Thm.~1]{heatone} recover a closed manifold from a specially chosen space--time source and the solution observed throughout an open set, including for the ordinary heat equation. Lassas and Wu \cite[Thm.~1.1]{lassaswu} treat complete manifolds with local space--time diffusion data. Both observe a spatial field where the source is supported. In the present experiment the spatial source and detector profiles are independently unknown and only the detector integral is observed.

\end{document}